\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The sharp spectral gap of random-to-random shuffling on linear extensions}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\file}[1]{\texttt{#1}}

\title[Random-to-random shuffling on linear extensions]{The sharp spectral gap of random-to-random shuffling on linear extensions}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Ayyer, Schilling and Thi\'ery extended random-to-random card shuffling to the linear extensions of a finite
poset $P$ with $n$ elements: a random letter of the linear extension walks to a random position, and whenever
its next neighbor on the way is comparable to it, the two stay in place and the walk goes on with this
neighbor. They conjectured in 2014 that for every poset that is not a chain the second largest eigenvalue of
this Markov chain is at most $(1+1/n)(1-2/n)$, with equality exactly for disconnected posets. For antichains
and disjoint unions of chains this follows from the spectrum found by Dieker and Saliola. Wang proved in 2026
that the spectral gap is at least $(n+1)/n^2$ for every poset, while the conjecture asks for $(n+2)/n^2$. We
prove the conjecture. For a poset with $r\ge2$ connected components the extremal eigenvalue has multiplicity
$r-1$. The proof of the bound reveals the linear extension letter by letter and is an induction on the number
of letters that are still unknown. It uses two facts about the order: an inequality of Fishburn for two minimal
elements, which follows from the FKG inequality, and an identity for three consecutive letters. The rest of it
is linear algebra and comes down to a form in two variables with an explicit positive determinant.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The shuffle}

Let $P$ be a finite poset with $n$ elements. We write a linear extension of $P$ as a word $x=x_1x_2\cdots x_n$
in which every element of $P$ occurs once and in which $x_i<x_j$ in $P$ implies $i<j$. Let $\LL(P)$ be the set of
these words and $e(P)$ their number. For $1\le k\le n-1$ let $\tau_k$ be the map from $\LL(P)$ to itself that
exchanges the letters $x_k$ and $x_{k+1}$ if they are incomparable in $P$, and leaves $x$ as it is otherwise.
This map is an involution.

Ayyer, Schilling and Thi\'ery \cite{AST} introduced the following Markov chain on $\LL(P)$. One step chooses two
positions $i$ and $j$ in $\{1,\dots,n\}$, independently and uniformly at random, and applies to the word the maps
\[
  \tau_i,\ \tau_{i+1},\ \dots,\ \tau_{j-1}\quad\text{if } i\le j,\qquad\qquad
  \tau_{i-1},\ \tau_{i-2},\ \dots,\ \tau_j\quad\text{if } i>j,
\]
one after the other in this order. We write $x\cdot T_{ij}$ for the result. So the transition matrix is
\begin{equation}\label{eq:M}
  M(x,y)=\frac1{n^2}\,\bigl|\{(i,j): x\cdot T_{ij}=y\}\bigr|\qquad(x,y\in\LL(P)).
\end{equation}
The letter at position $i$ walks step by step to position $j$. When the next letter on its way is comparable to
it, the two stay where they are, and the walk goes on with this next letter. For example, let
$P=\{a,b,c,d\}$ with $a<b$ as the only relation. In the word $acbd$ the move $T_{14}$ first exchanges $a$ and $c$.
Then $a$ is stopped by $b$, and $b$ goes on and changes places with $d$. The result is $cadb$. If $P$ is an
antichain, no letter is ever stopped, and the chain is the random-to-random shuffle of a deck of $n$ cards: take
out a random card and put it back at a random position.

The map $x\mapsto x\cdot T_{ji}$ is the inverse of $x\mapsto x\cdot T_{ij}$. Hence $M$ is symmetric, its eigenvalues
are real, and the largest one is $1$. If $P$ is a chain, there is only one word, so chains are excluded in what
follows. A poset is called \emph{disconnected} if its Hasse diagram is not connected as a graph. The connected
components do not change if we join every two comparable elements instead, because between two comparable
elements there is always a chain of covering relations.

\begin{conjecture}[Ayyer, Schilling and Thi\'ery {\cite[Conjecture 1.1]{AST}}]\label{conj:AST}
Let $P$ be a finite poset with $n$ elements that is not a chain. Then the second largest eigenvalue $\lambda_2$ of
$M$ satisfies
\begin{equation}\label{eq:conj}
  \lambda_2\le\Bigl(1+\frac1n\Bigr)\Bigl(1-\frac2n\Bigr),
\end{equation}
with equality if and only if $P$ is disconnected. Furthermore, all eigenvalues of $M$ are nonnegative.
\end{conjecture}

\subsection{What was known}

The last statement of the conjecture follows at once from the factorization of $M$ that is noted in \cite{AST}, see
Lemma~\ref{lem:factor}. The rest was known in the following cases.

The random-to-random shuffle of a deck of cards goes back to Diaconis and Saloff-Coste \cite{DSC},
\cite[Section 8.2]{DSCsurvey}. Uyemura-Reyes \cite{UR} showed that $(1+1/n)(1-2/n)$ is one of its eigenvalues.
Dieker and Saliola \cite{DS} found all eigenvalues and eigenspaces, also for decks in which some cards are equal. For a
deck of $n$ cards of $r\ge2$ different kinds the second largest eigenvalue is $(1+1/n)(1-2/n)$, with multiplicity $r-1$
\cite[Corollary 6]{DS}. Bernstein and Nestoridi \cite{BN} used these results to prove an upper bound for the mixing
time. Together with a lower bound of Subag \cite{Subag} this shows that the shuffle of $n$ different cards has a cutoff
at $\frac34n\log n$ steps.

For posets Ayyer, Schilling and Thi\'ery proved the conjecture for disjoint unions of chains
\cite[Proposition 3.1]{AST}. A union of $r$ chains behaves like a deck with $r$ kinds of cards. They also proved that
$(1+1/n)(1-2/n)$ is an eigenvalue for every disconnected poset \cite[Corollary 3.6]{AST}, and that the bound
\eqref{eq:conj} holds for two chains with the additional relation that the least element of one chain is below the
greatest element of the other \cite[Theorem 3.3]{AST}. They checked the conjecture numerically, in double precision, for
all posets with at most $7$ elements and for many with $8$ elements \cite[Section 3.1]{AST}.

In November 2026 Wang \cite{Wang} proved with optimal transport on the order polytope that the spectral gap
$1-\lambda_2$ is at least $(n+1)/n^2$ for every poset \cite[Corollary 1.4]{Wang}. Conjecture~\ref{conj:AST} says that
it is at least $(n+2)/n^2$. The same work shows that the chain mixes in $O(n\log n)$ steps, which was another
conjecture of \cite{AST}. Wang also obtained the lower bound $(n+2)/n^2$ for the gap of ordinal sums in which every
summand with more than one linear extension has at most $n/2$ elements \cite[Corollary 6.1]{Wang}, and stated an
inequality for functions on the order polytope that is equivalent to \eqref{eq:conj} \cite[(A.3)]{Wang}. The general
case remained open.

\subsection{The result}

\begin{theorem}\label{thm:main}
Conjecture~\ref{conj:AST} is true: for every finite poset $P$ with $n$ elements that is not a chain we have
$\lambda_2\le(1+1/n)(1-2/n)$, with equality if and only if $P$ is disconnected. If $P$ has $r\ge2$ connected components,
then the eigenvalue $(1+1/n)(1-2/n)$ has multiplicity $r-1$. Its eigenspace consists of the functions
\[
  G_c(x)=\sum_{i=1}^n i\,c(x_i)\qquad(x\in\LL(P)),
\]
where $c$ runs through the real functions on $P$ that are constant on every component and satisfy
$\sum_{q\in P}c(q)=0$.
\end{theorem}

Since $(1+1/n)(1-2/n)=1-(n+2)/n^2$, the relaxation time $1/(1-\lambda_2)$ is at most $n^2/(n+2)$ for every poset that is
not a chain, with equality exactly for the disconnected ones. This consequence of the conjecture was noted in
\cite[Section 2.1]{AST}. We do not improve the bound of Wang for the mixing time. Its order $n\log n$ is the right one for
antichains.

\subsection{The idea of the proof}

We reveal the word from left to right. Let $D_k$ be the space of the functions that depend only on the first $k$
letters and have mean $0$ as soon as the first $k-1$ letters are given. Every function on $\LL(P)$ is a constant plus a
sum of parts in $D_1,D_2,\dots,D_{n-1}$. If we regard $\tau_k$ as an operator on functions, it mixes only the parts in
$D_k$ and $D_{k+1}$. Let $A_k$ be the sum of the operators that belong to the walks from position $k$ to the positions
$k,k+1,\dots,n$. Then $n^2M=A_1^*A_1$ and $A_k=1+\tau_kA_{k+1}$, so it is natural to look for a bound for the norm of
$A_k$ by downward induction on $k$. The inequality that we carry along is stronger than a bound for the norm: it
contains an additional function $V\in D_k$ that can be chosen freely (Proposition~\ref{prop:main}).

In the proof of the bound the order of $P$ enters in two places only. The first is an inequality of Fishburn
\cite{Fishburn} for two minimal elements of a poset, which follows from the FKG inequality
(Lemmas~\ref{lem:fishburn} and~\ref{lem:first}). The second is an identity for three consecutive letters
(Lemma~\ref{lem:three}). It takes the place of the braid relation
$\tau_k\tau_{k+1}\tau_k=\tau_{k+1}\tau_k\tau_{k+1}$, which holds for all $k$ if and only if $P$ is a disjoint union of
chains \cite[Proposition 2.2]{AKS}. The rest of this proof is linear algebra. The step of the induction is an identity
between quadratic forms (Lemma~\ref{lem:step}), and what has to be shown in the end is that a form in two real variables
is positive definite. Its determinant has a short closed form, see~\eqref{eq:det}.

Section~\ref{sec:operators} introduces the operators. Section~\ref{sec:order} contains the two facts about the order,
and Sections~\ref{sec:induction} and~\ref{sec:positive} the induction. In Section~\ref{sec:equality} we show that
equality occurs only for disconnected posets, and in Section~\ref{sec:eigenfunctions} we compute the eigenfunctions and
complete the proof of the theorem. Section~\ref{sec:programs} describes two programs that check the statements for small
posets. The proof does not use them.

\section{Operators on functions of words}\label{sec:operators}

From now on $P$ is a poset with $n\ge2$ elements that is not a chain, and $L=\LL(P)$. All functions are real functions
on $L$, unless something else is said. Let
\[
  \ip fg=\frac1{|L|}\sum_{x\in L}f(x)g(x),\qquad \norm f^2=\ip ff .
\]
The \emph{mean} of $f$ is $\ip f1$. Adjoint operators, written with a star, and orthogonality refer to this inner
product. For a self-adjoint operator $B$ on a space of functions, $B\ge0$ means that $\ip f{Bf}\ge0$ for all $f$ in this
space. Then $\ip f{Bf}=0$ only if $Bf=0$.

We use the letter $\tau_k$ also for the operator $(\tau_kf)(x)=f(\tau_kx)$. Since the map $\tau_k$ is an involution, the
operator is self-adjoint, $\tau_k^2=1$ and $\norm{\tau_kf}=\norm f$. In a product of operators the leftmost factor acts
first on the word: $(\tau_k\tau_lf)(x)=(\tau_lf)(\tau_kx)=f(\tau_l(\tau_kx))$. For $1\le k\le n$ let
\begin{equation}\label{eq:A}
  A_k=\sum_{j=k}^n\tau_k\tau_{k+1}\cdots\tau_{j-1},
\end{equation}
where the summand for $j=k$ is the identity. Thus $A_n=1$, and $A_k=1+\tau_kA_{k+1}$ for $k<n$.

\begin{lemma}\label{lem:factor}
Let $M$ act on functions by $(Mf)(x)=\sum_{y\in L}M(x,y)f(y)$. Then $n^2M=A_1^*A_1$. In particular, all eigenvalues of
$M$ are nonnegative.
\end{lemma}

\begin{proof}
By \eqref{eq:M} we have $n^2(Mf)(x)=\sum_{i,j}f(x\cdot T_{ij})$. On the other hand,
\[
  A_1^*A_1=\sum_{i,j=1}^n\tau_{i-1}\cdots\tau_2\tau_1\,\tau_1\tau_2\cdots\tau_{j-1}.
\]
Since $\tau_l^2=1$ for all $l$, the factors in the middle cancel in pairs. What remains is
$\tau_i\tau_{i+1}\cdots\tau_{j-1}$ if $i\le j$, and $\tau_{i-1}\tau_{i-2}\cdots\tau_j$ if $i>j$. This is the operator that
sends $f$ to the function $x\mapsto f(x\cdot T_{ij})$.
\end{proof}

Hence $n^2\ip g{Mg}=\norm{A_1g}^2$ for every function $g$. The constant functions are eigenfunctions of $M$ with
eigenvalue $1$. Since $M$ is self-adjoint, it maps the space of the functions with mean $0$ to itself. We shall prove
\begin{equation}\label{eq:bound}
  \norm{A_1g}^2\le(n+1)(n-2)\,\norm g^2\qquad\text{for every function $g$ with mean $0$.}
\end{equation}
Note that $(1+\frac1n)(1-\frac2n)=(n+1)(n-2)/n^2<1$. So \eqref{eq:bound} shows that the eigenvalue $1$ of $M$ is simple,
that $\lambda_2$ is the largest eigenvalue of $M$ on the functions with mean $0$, and that \eqref{eq:conj} holds.
Moreover, it says that the operator $(n+1)(n-2)-n^2M$ is nonnegative on the functions with mean $0$. Therefore a
function $g$ with mean $0$ satisfies
\begin{equation}\label{eq:equality}
  n^2Mg=(n+1)(n-2)\,g\quad\text{if and only if}\quad\norm{A_1g}^2=(n+1)(n-2)\,\norm g^2 .
\end{equation}

\subsection*{Functions of the first letters}

For $0\le k\le n$ let $(Q_kf)(x)$ be the mean of $f$ over all words in $L$ that begin with $x_1\cdots x_k$. Then $Q_k$
is the orthogonal projection onto the functions that depend only on the first $k$ letters. The function $Q_0f$ is
constant, its value is the mean of $f$, and $Q_{n-1}=Q_n=1$ because the first $n-1$ letters determine the word. For
$j\le k$ we have $Q_jQ_k=Q_kQ_j=Q_j$. So $Q_k-Q_{k-1}$ is an orthogonal projection for $1\le k\le n$. Let $D_k$ be its
range. It consists of the functions that depend only on the first $k$ letters and have mean $0$ on every set of words
with given first $k-1$ letters. We have $D_n=0$, and some of the other spaces $D_k$ can be $0$ as well. The spaces
$D_1,\dots,D_{n-1}$ are orthogonal to each other and to the constants, and every function $f$ is the sum of its mean and of
its parts $(Q_k-Q_{k-1})f$ in $D_k$.

\begin{lemma}\label{lem:commute}
Let $1\le k\le n-1$.
\begin{enumerate}
\item[(a)] If $f$ depends only on the first $k-1$ letters, then $\tau_kf=f$. In particular, $\tau_kf=f$ for all
$f\in D_j$ with $j<k$.
\item[(b)] The operator $\tau_k$ maps $D_k\oplus D_{k+1}$ to itself, and it maps $D_i$ to itself for every $i\ge k+2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $\tau_k$ does not change the first $k-1$ letters.

(b) By (a) we have $\tau_kQ_j=Q_j$ for $j<k$, and by taking adjoints $Q_j\tau_k=Q_j$. Now let $j>k$. The map $\tau_k$
changes only the first $k+1\le j$ letters, in a way that depends only on these letters. So two words have the same first
$j$ letters if and only if their images under $\tau_k$ have the same first $j$ letters. Thus the map $\tau_k$
permutes the sets of words with given first $j$ letters, and this gives $\tau_kQ_j=Q_j\tau_k$. We have shown that $\tau_k$
commutes with every $Q_j$ except possibly $Q_k$. So it commutes with $Q_{k+1}-Q_{k-1}$, which is the projection onto
$D_k\oplus D_{k+1}$, and with $Q_i-Q_{i-1}$ for $i\ge k+2$.
\end{proof}

Hence for $1\le k\le n-1$ and $a\in D_k$ we can write
\begin{equation}\label{eq:RS}
  \tau_ka=R_ka+S_ka,\qquad R_ka\in D_k,\quad S_ka\in D_{k+1}.
\end{equation}
For $a,a'\in D_k$ we have $\ip{R_ka}{a'}=\ip{\tau_ka}{a'}=\ip a{\tau_ka'}=\ip a{R_ka'}$. So $R_k$ is a self-adjoint
operator on $D_k$. Moreover $\norm{R_ka}^2+\norm{S_ka}^2=\norm a^2$, and therefore the eigenvalues of $R_k$ lie in
$[-1,1]$. For $k=n-1$ we have $S_{n-1}=0$, since $D_n=0$.

\section{Two facts about the order}\label{sec:order}

\subsection{The first letter}

For elements $i,j$ of a poset $Q$ let $Q-i$ and $Q-i-j$ be the posets that are left when $i$, or $i$ and $j$, are removed.

\begin{lemma}[Fishburn]\label{lem:fishburn}
Let $Q$ be a poset with $N\ge2$ elements, and let $i$ and $j$ be two different minimal elements of $Q$. Then
\[
  (N-1)\,e(Q)\,e(Q-i-j)\ge N\,e(Q-i)\,e(Q-j).
\]
\end{lemma}

This is a special case of an inequality of Fishburn \cite{Fishburn}. For $N>2$ it is, in the form above, the lower bound
in \cite[Theorem 1.1]{CP}, where Chan and Pak also prove an upper bound. For $N=2$ both sides are equal to $2$. For
completeness we give a proof with the order polytope \cite{Stanley}.

\begin{proof}
For a poset $K$ with $q$ elements let $O(K)$ be the set of all $t\in[0,1]^K$ such that $t_c\le t_d$ whenever $c<d$ in
$K$. Up to a set of measure $0$, it is the disjoint union of the simplices $\{0<t_{x_1}<t_{x_2}<\dots<t_{x_q}<1\}$, one for
every linear extension $x$ of $K$. So its volume is $e(K)/q!$.

Now let $K=Q-i-j$. For $t\in O(K)$ let $u(t)$ be the minimum of $1$ and all $t_c$ with $c>i$, and let $v(t)$ be the
minimum of $1$ and all $t_c$ with $c>j$. The elements $i$ and $j$ are minimal, and hence incomparable. So a point of
$O(Q)$ consists of a point $t\in O(K)$ and of two numbers $t_i\in[0,u(t)]$ and $t_j\in[0,v(t)]$, and we get
\begin{equation}\label{eq:volumes}
  \frac{e(Q)}{N!}=\int uv,\qquad\frac{e(Q-j)}{(N-1)!}=\int u,\qquad\frac{e(Q-i)}{(N-1)!}=\int v,\qquad
  \frac{e(K)}{(N-2)!}=\int 1,
\end{equation}
where all integrals are taken over $O(K)$. (For $N=2$ this is a single point of measure $1$, and all four numbers are
$1$.) The functions $u$ and $v$ are increasing in every coordinate. With any two points $O(K)$ also contains their
coordinatewise minimum and maximum. So the inequality of Fortuin, Kasteleyn and Ginibre \cite{FKG} gives
\begin{equation}\label{eq:fkg}
  \int uv\cdot\int1\;\ge\;\int u\cdot\int v .
\end{equation}
The theorem in \cite{FKG} is about finite distributive lattices. We apply it, with the counting measure, to the points
of $O(K)$ whose coordinates are multiples of $1/l$, divide both sides by $l^{2(N-2)}$, and let $l$ tend to infinity.
From \eqref{eq:volumes} and \eqref{eq:fkg} we get
\[
  e(Q)\,e(K)\ge\frac{N!\,(N-2)!}{(N-1)!\,(N-1)!}\;e(Q-i)\,e(Q-j)=\frac N{N-1}\;e(Q-i)\,e(Q-j). \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:first}
Let $1\le k\le n-1$. Then $\ip a{R_ka}\le-\frac1{n-k}\norm a^2$ for every $a\in D_k$.
\end{lemma}

\begin{proof}
Fix the first $k-1$ letters. The words in $L$ that begin with them are obtained by adding the linear extensions
$y=y_1y_2\cdots y_N$ of the poset $Q$ that is formed by the other $N=n-k+1\ge2$ elements. On these words $a$ is a function
of $y_1$ and has mean $0$, and $\tau_k$ exchanges $y_1$ and $y_2$ if they are incomparable. Since
$\ip a{R_ka}=\ip a{\tau_ka}$, it is enough to prove the following. If $Q$ is a poset with $N\ge2$ elements, and $h$ is a
function on $\LL(Q)$ with mean $0$ that depends only on the first letter, then
\begin{equation}\label{eq:first}
  \ip h{\tau_1h}\le-\frac1{N-1}\norm h^2 .
\end{equation}
The claim follows by averaging over the possible choices of the first $k-1$ letters.

The first letter of a word is a minimal element of $Q$. A minimal element $i$ is the first letter of $e(Q-i)$ words, that
is, with probability $\pi_i=e(Q-i)/e(Q)$. Let $h(i)$ be the value of $h$ on these words. Since the map $\tau_1$ permutes
the words, we have
\[
  \norm h^2-\ip h{\tau_1h}=\tfrac12\norm{h-\tau_1h}^2 .
\]
The function $h-\tau_1h$ is $0$ on every word $y$ in which $y_1$ and $y_2$ are comparable. In every other word $y_2=j$ is
minimal as well, because $y_1=i$ is the only letter before it and is not below it, and $h-\tau_1h$ has the value
$h(i)-h(j)$. Conversely, for two different minimal elements $i$ and $j$ there are $e(Q-i-j)$ words that begin with $ij$.
With Lemma~\ref{lem:fishburn} we get
\begin{align*}
  \norm h^2-\ip h{\tau_1h}&=\frac12\sum_{i\ne j}\frac{e(Q-i-j)}{e(Q)}\bigl(h(i)-h(j)\bigr)^2\\
  &\ge\frac N{N-1}\cdot\frac12\sum_{i\ne j}\pi_i\pi_j\bigl(h(i)-h(j)\bigr)^2=\frac N{N-1}\norm h^2,
\end{align*}
where the sums run over all ordered pairs of different minimal elements, and the last step uses $\sum_i\pi_i=1$ and
$\sum_i\pi_ih(i)=0$. This is \eqref{eq:first}.
\end{proof}

For $1\le k\le n-1$ we put
\[
  Y_k=-\bigl(1+(n-k)R_k\bigr),
\]
a self-adjoint operator on $D_k$. By Lemma~\ref{lem:first}, and because the eigenvalues of $R_k$ are at least $-1$, all
eigenvalues of $Y_k$ lie in the interval
\begin{equation}\label{eq:Y}
  0\le y\le n-k-1 .
\end{equation}
In particular $Y_{n-1}=0$, which means $R_{n-1}=-1$.

\subsection{Three consecutive letters}

\begin{lemma}\label{lem:three}
Let $1\le k\le n-2$, and let $a$ be a function that depends only on the first $k$ letters. Then
\begin{equation}\label{eq:beta}
  \beta_k(a):=\ip{\tau_ka}{\tau_{k+1}\tau_ka}-\ip a{\tau_ka}=\frac1{2|L|}\sum_x\bigl(a(x)-a(\tau_kx)\bigr)^2\ge0,
\end{equation}
where the sum is over all $x\in L$ such that $x_k$ and $x_{k+1}$ are incomparable and both of them are below $x_{k+2}$.
\end{lemma}

If $\tau_k$ and $\tau_{k+1}$ satisfy the braid relation, then $\tau_{k+1}a=a$ shows directly that
$\ip{\tau_ka}{\tau_{k+1}\tau_ka}=\ip a{\tau_{k+1}\tau_k\tau_{k+1}a}=\ip a{\tau_ka}$. So $\beta_k(a)$ can differ from $0$ only
where the braid relation fails.

\begin{proof}
We divide $L$ into classes: two words are in the same class if they have the same letters at all positions except
possibly $k$, $k+1$ and $k+2$. In the words of one class these three positions contain the same three elements of $P$, in
all orders that respect the relations among these three. The maps $\tau_k$ and $\tau_{k+1}$ map every class to itself,
and within a class $a(x)$ depends only on the letter $x_k$. For a letter $\xi$ we write $a(\xi)$ for the value of $a$ on the
words of the class with $x_k=\xi$.

For $x\in L$ let $x'$ be the letter at position $k$ of $\tau_kx$, and let $x''$ be the letter at position $k$ of
$\tau_k(\tau_{k+1}x)$. Since $(\tau_{k+1}\tau_ka)(x)=a(\tau_k(\tau_{k+1}x))$, the two scalar products in \eqref{eq:beta} are the
means of $a(x')a(x'')$ and of $a(x_k)a(x')$ over all $x\in L$. We compare the sums of these two products over one class. Up to
the names of the letters there are five possibilities for the relations among the three elements, and
Table~\ref{tab:three} lists the letters $x_k$, $x'$ and $x''$ for all words.

\begin{table}[ht]
\centering
\begin{tabular}{llccc}
\toprule
relations & $x_kx_{k+1}x_{k+2}$ & $x_k$ & $x'$ & $x''$\\
\midrule
none & $\xi\eta\zeta$, for all six orders & $\xi$ & $\eta$ & $\zeta$\\
\midrule
$\xi<\eta$ & $\xi\eta\zeta$ & $\xi$ & $\xi$ & $\zeta$\\
 & $\xi\zeta\eta$ & $\xi$ & $\zeta$ & $\xi$\\
 & $\zeta\xi\eta$ & $\zeta$ & $\xi$ & $\xi$\\
\midrule
$\xi<\eta$, $\xi<\zeta$ & $\xi\eta\zeta$ & $\xi$ & $\xi$ & $\xi$\\
 & $\xi\zeta\eta$ & $\xi$ & $\xi$ & $\xi$\\
\midrule
$\xi<\eta<\zeta$ & $\xi\eta\zeta$ & $\xi$ & $\xi$ & $\xi$\\
\midrule
$\xi<\zeta$, $\eta<\zeta$ & $\xi\eta\zeta$ & $\xi$ & $\eta$ & $\eta$\\
 & $\eta\xi\zeta$ & $\eta$ & $\xi$ & $\xi$\\
\bottomrule
\end{tabular}
\caption{The letter at position $k$ of $x$, of $\tau_kx$ and of $\tau_k(\tau_{k+1}x)$.}
\label{tab:three}
\end{table}

In the first case both sums run over all ordered pairs of different letters, and they are equal. In the second case both
sums are $a(\xi)^2+2a(\xi)a(\zeta)$. In the third case both are $2a(\xi)^2$, and in the fourth both are $a(\xi)^2$. In the last
case they are $a(\xi)^2+a(\eta)^2$ and $2a(\xi)a(\eta)$. The difference is
\[
  \bigl(a(\xi)-a(\eta)\bigr)^2=\frac12\sum_x\bigl(a(x)-a(\tau_kx)\bigr)^2,
\]
where the sum is over the two words $x$ of the class. A word $x$ belongs to a class of the last kind exactly if $x_k$ and
$x_{k+1}$ are incomparable and both are below $x_{k+2}$. This proves \eqref{eq:beta}.
\end{proof}

The next lemma connects the two facts.

\begin{lemma}\label{lem:SYS}
Let $1\le k\le n-2$ and $a\in D_k$. Then
\[
  \ip{S_ka}{Y_{k+1}S_ka}=\ip a{Y_k(1-R_k)a}-(n-k-1)\,\beta_k(a).
\]
\end{lemma}

\begin{proof}
Write $R=R_k$, $S=S_k$ and $p=n-k$. The function $Ra$ depends only on the first $k$ letters, so $\tau_{k+1}Ra=Ra$ by
Lemma~\ref{lem:commute}(a). Moreover $Sa$ is orthogonal to $Ra$. Hence $\ip{Ra}{\tau_{k+1}Sa}=\ip{\tau_{k+1}Ra}{Sa}=0$ and
\[
  \ip{\tau_ka}{\tau_{k+1}\tau_ka}=\ip{Ra+Sa}{Ra+\tau_{k+1}Sa}=\norm{Ra}^2+\ip{Sa}{R_{k+1}Sa}.
\]
By the definition of $\beta_k(a)$ this gives $\ip{Sa}{R_{k+1}Sa}=\beta_k(a)+\ip a{(R-R^2)a}$. Since
$Y_{k+1}=-(1+(p-1)R_{k+1})$ and $\norm{Sa}^2=\ip a{(1-R^2)a}$, we get
\[
  \ip{Sa}{Y_{k+1}Sa}=-\ip a{(1-R^2)a}-(p-1)\ip a{(R-R^2)a}-(p-1)\beta_k(a).
\]
Now $(1-R^2)+(p-1)(R-R^2)=\bigl(1+R+(p-1)R\bigr)(1-R)=(1+pR)(1-R)=-Y_k(1-R)$.
\end{proof}

\section{The induction}\label{sec:induction}

For a function $g$ and $1\le k\le n$ let
\[
  g_k=(Q_k-Q_{k-1})g,\qquad g_{\ge k}=g-Q_{k-1}g=g_k+g_{k+1}+\dots+g_{n-1},\qquad w_k=A_kg_{\ge k}.
\]
So $g_k$ is the part of $g$ in $D_k$. Let $k\le n-1$. The operator $A_{k+1}$ is a sum of $n-k$ products of operators
$\tau_l$ with $l>k$, so $A_{k+1}g_k=(n-k)g_k$ by Lemma~\ref{lem:commute}(a). With $A_k=1+\tau_kA_{k+1}$ and
$g_{\ge k}=g_k+g_{\ge k+1}$ we get
\begin{equation}\label{eq:rec}
  w_k=g_{\ge k}+\tau_k\bigl((n-k)g_k+w_{k+1}\bigr)\quad(1\le k\le n-1),\qquad w_n=0.
\end{equation}
By Lemma~\ref{lem:commute}(b) and downward induction on $k$, the function $w_k$ lies in $D_k\oplus\dots\oplus D_{n-1}$.

For an integer $m\ge2$ let
\[
  \kappa_m=\frac{m+1}m,\qquad\sigma_m=(m+1)(m-2).
\]
For $1\le k\le n-1$ we put $m=n-k+1$. This is the number of letters that are still unknown when the first $k-1$ letters
are given. For a function $g$ and for $V\in D_k$ let
\begin{equation}\label{eq:Delta}
  \Delta_k(g,V)=\sigma_m\norm{g_{\ge k}}^2-\norm{w_k}^2-2\kappa_m\ip{w_k}V+\ip V{Y_kV}.
\end{equation}

\begin{proposition}\label{prop:main}
Let $1\le k\le n-1$. Then $\Delta_k(g,V)\ge0$ for every function $g$ and every $V\in D_k$.
\end{proposition}

If $k=1$, $V=0$, and $g$ has mean $0$, then $m=n$, $g_{\ge1}=g$ and $w_1=A_1g$. So the proposition contains the bound
\eqref{eq:bound}. In the step from $k+1$ to $k$ we shall need $\Delta_{k+1}(g,V')$ for a function $V'\ne0$ even when $V=0$.
The step is based on an identity.

\begin{lemma}\label{lem:step}
Let $1\le k\le n-2$, $m=n-k+1$ and $p=m-1=n-k$. Let $g$ be a function and $V,C\in D_k$. Put
\[
  a=g_k,\qquad b=g_{k+1},
\]
let $w$ be the part of $w_{k+1}$ in $D_{k+1}$, and let $u_i$ be the part of $w_{k+1}$ in $D_i$ for $k+2\le i\le n-1$. Then
\begin{equation}\label{eq:step}
\begin{aligned}
  \Delta_k(g,V)={}&\kappa_m\Delta_{k+1}(g,S_kC)+H_k(a,b,w;V,C)\\
  &+\frac1m\sum_{i=k+2}^{n-1}\norm{mg_i-\tau_ku_i}^2+\kappa_m(m-2)\,\beta_k(C),
\end{aligned}
\end{equation}
where, with $R=R_k$, $S=S_k$, $Y=Y_k$ and $\kappa=\kappa_m$,
\begin{align}
  H_k(a,b,w;V,C)={}&\ip a{(m-2+2Y)a}+m\norm b^2+\frac1m\norm w^2\notag\\
  &-2p\ip{Sa}b-2\ip{Sa}w-2\ip{\tau_kw}b\label{eq:H}\\
  &+\frac{2(m+1)}p\ip w{SC}-\kappa\ip C{Y(1-R)C}\notag\\
  &+2\kappa\ip{Ya}V-2\kappa\ip w{SV}+\ip V{YV}.\notag
\end{align}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:commute}(b), $\tau_k$ maps $D_k\oplus D_{k+1}$ and every $D_i$ with $i\ge k+2$ to itself. So
\eqref{eq:rec} shows that $w_k$ has the part
\[
  z=a+b+\tau_k(pa+w)
\]
in $D_k\oplus D_{k+1}$, and the part $g_i+\tau_ku_i$ in $D_i$ for $i\ge k+2$. Hence
\begin{equation}\label{eq:wk}
  \norm{w_k}^2+2\kappa\ip{w_k}V=\norm z^2+2\kappa\ip zV+\sum_{i\ge k+2}\norm{g_i+\tau_ku_i}^2 .
\end{equation}
Since $\norm{\tau_ku_i}=\norm{u_i}$, expanding the squares gives
\begin{equation}\label{eq:gi}
  \norm{g_i+\tau_ku_i}^2=(m+1)\norm{g_i}^2+\kappa\norm{u_i}^2-\frac1m\norm{mg_i-\tau_ku_i}^2 .
\end{equation}

Next we write out $\Delta_{k+1}(g,SC)$. Here $m-1$ takes the place of $m$, and $\kappa_{m-1}=m/p$. By
Lemma~\ref{lem:SYS} with $n-k-1=m-2$ we have $\ip{SC}{Y_{k+1}SC}=\ip C{Y(1-R)C}-(m-2)\beta_k(C)$. So
\begin{align*}
  \Delta_{k+1}(g,SC)={}&\sigma_{m-1}\Bigl(\norm b^2+\sum_{i\ge k+2}\norm{g_i}^2\Bigr)-\norm w^2-\sum_{i\ge k+2}\norm{u_i}^2\\
  &-\frac{2m}p\ip w{SC}+\ip C{Y(1-R)C}-(m-2)\beta_k(C).
\end{align*}
We multiply this by $\kappa$ and use $\kappa m=m+1$ and
\[
  \kappa\sigma_{m-1}=\frac{m+1}m\cdot m(m-3)=(m+1)(m-3)=\sigma_m-(m+1).
\]
Then we subtract the result from $\Delta_k(g,V)$, in which we insert \eqref{eq:wk} and \eqref{eq:gi}. The terms
with $\norm{g_i}^2$ and with $\norm{u_i}^2$ cancel for $i\ge k+2$, and we obtain
\[
  \Delta_k(g,V)-\kappa\Delta_{k+1}(g,SC)=H+\frac1m\sum_{i\ge k+2}\norm{mg_i-\tau_ku_i}^2+\kappa(m-2)\beta_k(C)
\]
with
\begin{equation}\label{eq:Hraw}
\begin{aligned}
  H={}&\sigma_m\norm a^2+(m+1)\norm b^2+\kappa\norm w^2-\norm z^2-2\kappa\ip zV+\ip V{YV}\\
  &+\frac{2(m+1)}p\ip w{SC}-\kappa\ip C{Y(1-R)C}.
\end{aligned}
\end{equation}

It remains to show that $H$ is the form in \eqref{eq:H}. The functions $a\in D_k$ and $b,w\in D_{k+1}$ satisfy
$\ip ab=\ip aw=0$, and $\ip a{\tau_kw}=\ip{\tau_ka}w=\ip{Sa}w$. Hence
\begin{align*}
  \norm z^2&=\norm{a+b}^2+\norm{pa+w}^2+2\ip{a+b}{\tau_k(pa+w)}\\
  &=(1+p^2)\norm a^2+\norm b^2+\norm w^2+2p\ip a{Ra}+2\ip{Sa}w+2p\ip{Sa}b+2\ip{\tau_kw}b .
\end{align*}
Here $p\ip a{Ra}=-\ip a{(1+Y)a}$ by the definition of $Y$. So the terms with $a$ alone are
$(p^2-1)\norm a^2-2\ip a{Ya}$ in $\norm z^2$, and
\[
  \sigma_m\norm a^2-(p^2-1)\norm a^2+2\ip a{Ya}=\ip a{(m-2+2Y)a}
\]
in $H$, because $\sigma_m-(p^2-1)=(m+1)(m-2)-m(m-2)=m-2$. The coefficients of $\norm b^2$ and $\norm w^2$ in $H$ are $m$ and
$\kappa-1=1/m$. Finally,
\[
  \ip zV=\ip{a+pRa}V+\ip{\tau_kw}V=-\ip{Ya}V+\ip w{SV}.
\]
Inserting all this in \eqref{eq:Hraw} we get \eqref{eq:H}.
\end{proof}

In \eqref{eq:step} the two terms at the end are nonnegative, the last one by Lemma~\ref{lem:three}. The function $C$ can
be chosen freely. In the next section we show that there is a $C$ with $H_k(a,b,w;V,C)\ge0$, whatever $a,b,w,V$ are
(Lemma~\ref{lem:positive}). This is all we need.

\begin{proof}[Proof of Proposition~\ref{prop:main}]
We use downward induction on $k$. If $k=n-1$, then $m=2$, $\sigma_2=0$, $Y_{n-1}=0$, $R_{n-1}=-1$ and $S_{n-1}=0$. So
\eqref{eq:rec} gives $w_{n-1}=g_{n-1}+\tau_{n-1}g_{n-1}=g_{n-1}+R_{n-1}g_{n-1}=0$, and $\Delta_{n-1}(g,V)=0$.

Let $k\le n-2$, and suppose that $\Delta_{k+1}(g,V')\ge0$ for all functions $g$ and all $V'\in D_{k+1}$. Given $g$ and $V$, we
choose $C$ as in Lemma~\ref{lem:positive}. Then all four terms on the right side of \eqref{eq:step} are nonnegative, the
first one by the induction hypothesis for $V'=S_kC$. The function $C$ depends on $g$ and $V$. This is allowed, since the
induction hypothesis holds for every $V'$.
\end{proof}

\section{The form is nonnegative}\label{sec:positive}

In this section $1\le k\le n-2$, $m=n-k+1$, $p=m-1$ and $\kappa=(m+1)/m$. So $m\ge3$ and $p\ge2$.

\begin{lemma}\label{lem:positive}
Let $a,V\in D_k$ and $b,w\in D_{k+1}$. There is a $C\in D_k$ with $H_k(a,b,w;V,C)\ge0$. If $V=0$, then $C$ can be chosen
such that, in addition, $H_k(a,b,w;0,C)=0$ implies the following:
\begin{enumerate}
\item[(a)] $Y_ka=0$.
\item[(b)] If $a=0$, then $w=m\,\tau_kb$.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $R,S,Y$ for $R_k,S_k,Y_k$.

\medskip
\emph{Splitting the form.} For $f\in D_{k+1}$ let $R'f$ be the part of $\tau_kf$ in $D_{k+1}$. The part in $D_k$ is $S^*f$,
because $\ip{\tau_kf}{a'}=\ip f{\tau_ka'}=\ip f{Sa'}$ for all $a'\in D_k$. The operator $R'$ is self-adjoint like $R$, and
$\tau_k^2=1$ on $D_k\oplus D_{k+1}$ gives
\begin{equation}\label{eq:block}
  R^2+S^*S=1,\qquad SR+R'S=0,\qquad SS^*+R'^2=1.
\end{equation}

Let $\varepsilon_1,\varepsilon_2,\dots$ be an orthonormal basis of $D_k$ with $R\varepsilon_i=\rho_i\varepsilon_i$. Then
$Y\varepsilon_i=y_i\varepsilon_i$ with $y_i=-(1+p\rho_i)$, and $0\le y_i\le m-2$ by \eqref{eq:Y}. Put $s_i=\sqrt{1-\rho_i^2}$.
The first equation in \eqref{eq:block} gives $\ip{S\varepsilon_i}{S\varepsilon_j}=\ip{\varepsilon_i}{(1-R^2)\varepsilon_j}$. So the
functions $S\varepsilon_i$ are orthogonal to each other and have the norms $s_i$. For every $i$ with $s_i>0$ let
$\varphi_i=S\varepsilon_i/s_i$. These functions are orthonormal, and the second equation gives $R'\varphi_i=-\rho_i\varphi_i$. Let
$Z$ be the space of all $f\in D_{k+1}$ that are orthogonal to all $\varphi_i$. Since $R'$ is self-adjoint and maps the span
of the $\varphi_i$ to itself, it maps $Z$ to itself. For $f\in Z$ we have $S^*f=0$, because
$\ip{S^*f}{\varepsilon_i}=\ip f{S\varepsilon_i}=0$ for all $i$. So $\tau_kf=R'f$ for $f\in Z$, and $\norm{R'f}=\norm f$.

Now we write
\begin{gather*}
  a=\sum_ia_i\varepsilon_i,\qquad V=\sum_iV_i\varepsilon_i,\qquad C=\sum_iC_i\varepsilon_i,\\
  b=b_Z+\sum_{s_i>0}b_i\varphi_i,\qquad w=w_Z+\sum_{s_i>0}w_i\varphi_i
\end{gather*}
with real numbers $a_i,V_i,C_i,b_i,w_i$ and with $b_Z,w_Z\in Z$. We have $R\varepsilon_i=\rho_i\varepsilon_i$ and
$Y\varepsilon_i=y_i\varepsilon_i$ for all $i$. If $s_i>0$, then $S\varepsilon_i=s_i\varphi_i$ and $R'\varphi_i=-\rho_i\varphi_i$, and if
$s_i=0$, then $S\varepsilon_i=0$. Moreover $\ip{\tau_kw}b=\ip{R'w}b$. So $H_k$ is a sum of one term for $Z$ and of one term for
every $i$. The number $C_i$ occurs only in the term for $i$. Therefore we can treat the terms one by one.

\medskip
\emph{The term for $Z$.} It is
\begin{equation}\label{eq:Z}
  m\norm{b_Z}^2+\frac1m\norm{w_Z}^2-2\ip{R'w_Z}{b_Z}=\frac1m\norm{w_Z-mR'b_Z}^2\ge0.
\end{equation}

\medskip
\emph{The terms with $s_i>0$.} We omit the index $i$. From $y=-(1+p\rho)$ and $p=m-1$ we get
\begin{equation}\label{eq:y}
  -\rho=\frac{1+y}p,\qquad 1-\rho=\frac{m+y}p,\qquad s^2=(1-\rho)(1+\rho)=\frac{(m+y)(m-2-y)}{p^2}.
\end{equation}
So $s>0$ means that $y<m-2$. The term is
\begin{equation}\label{eq:h}
\begin{aligned}
  h={}&(m-2+2y)a^2+mb^2+\frac{w^2}m-2ps\,ab-2s\,aw-\frac{2(1+y)}p\,wb\\
  &+\frac{2(m+1)s}p\,wC-\frac{\kappa y(m+y)}p\,C^2+2\kappa y\,aV-2\kappa s\,wV+yV^2,
\end{aligned}
\end{equation}
where $a,b,w,V,C$ are now real numbers.

\smallskip
\emph{Case $y=0$.} Then $p^2s^2=m(m-2)$, and $C$ occurs in $h$ only in the product $wC$. We choose $C$ such that this term
cancels the products of $w$ with $a$, $b$ and $V$:
\[
  C=\frac p{m+1}\Bigl(a+\frac b{ps}+\kappa V\Bigr).
\]
Then $w^2/m$ is the only term with $w$ that is left, and there is no other term with $V$. So
\begin{equation}\label{eq:casezero}
  h=\frac{w^2}m+(m-2)a^2+mb^2-2\sqrt{m(m-2)}\,ab=\frac{w^2}m+\bigl(\sqrt m\,b-\sqrt{m-2}\,a\bigr)^2\ge0.
\end{equation}

\smallskip
\emph{Case $0<y<m-2$.} Now the two terms with $C$ in \eqref{eq:h} form a concave quadratic polynomial in $C$. We choose the
point where it is largest:
\[
  C=\frac{ms}{y(m+y)}\,w.
\]
By \eqref{eq:y} the two terms with $C$ then add up to
\[
  \frac{m(m+1)s^2}{py(m+y)}\,w^2=\frac{m(m+1)(m-2-y)}{p^3y}\,w^2 .
\]
We complete the squares for $V$ and for $b$:
\begin{align*}
  yV^2+2\kappa(ya-sw)V&=y\Bigl(V+\frac\kappa y(ya-sw)\Bigr)^2-\frac{\kappa^2}y(ya-sw)^2,\\
  mb^2-2\Bigl(psa+\frac{1+y}pw\Bigr)b&=m\Bigl(b-\frac{ps}ma-\frac{1+y}{pm}w\Bigr)^2-\frac1m\Bigl(psa+\frac{1+y}pw\Bigr)^2 .
\end{align*}
This gives
\begin{equation}\label{eq:squares}
  h=y\Bigl(V+\frac\kappa y(ya-sw)\Bigr)^2+m\Bigl(b-\frac{ps}ma-\frac{1+y}{pm}w\Bigr)^2+Aa^2+2Baw+Ww^2
\end{equation}
with
\begin{align*}
  A&=m-2+2y-\kappa^2y-\frac{p^2s^2}m,\qquad B=-s+\kappa^2s-\frac{s(1+y)}m,\\
  W&=\frac1m-\frac{\kappa^2s^2}y+\frac{m(m+1)(m-2-y)}{p^3y}-\frac{(1+y)^2}{p^2m}.
\end{align*}
These coefficients can be simplified. We have $\kappa^2=1+(2m+1)/m^2$, and \eqref{eq:y} gives
\[
  \frac{p^2s^2}m=m-2-\frac{y(2+y)}m,\qquad \frac1m-\frac{(1+y)^2}{p^2m}=\frac{p^2-(1+y)^2}{p^2m}=\frac{s^2}m .
\]
Hence
\begin{equation}\label{eq:ABW}
\begin{gathered}
  A=\frac{y(m^2-1+my)}{m^2},\qquad B=\frac{s(m+1-my)}{m^2},\\
  W=\frac{m-2-y}{p^2m^2}\Bigl(my-(2m+1)+\frac{m(m+1)}{py}\Bigr).
\end{gathered}
\end{equation}
For $A$ and $B$ this is immediate. For $W$ we take out the factor $(m-2-y)/(p^2m^2)$ of $s^2/m$, of $\kappa^2s^2/y$ and of the
third term. What remains is
\begin{align*}
  m(m+y)&-\frac{(m+1)^2(m+y)}y+\frac{m^3(m+1)}{py}\\
  &=my-(2m+1)+\frac{m(m+1)}y\Bigl(\frac{m^2}p-(m+1)\Bigr),
\end{align*}
and $m^2-(m+1)p=1$.

Clearly $A>0$. For the determinant \eqref{eq:ABW} and \eqref{eq:y} give
\begin{align*}
  AW-B^2={}&\frac{m-2-y}{p^2m^4}\Bigl[(m^2-1+my)\Bigl(my^2-(2m+1)y+\frac{m(m+1)}p\Bigr)\\
  &\qquad\qquad\quad-(m+y)(m+1-my)^2\Bigr].
\end{align*}
Expanded in powers of $y$, and with $m^2-1=(m+1)p$, the two products in the bracket are
\begin{gather*}
  m^2y^3+m(m^2-2m-2)y^2+\Bigl(\frac{m^2(m+1)}p-(m^2-1)(2m+1)\Bigr)y+m(m+1)^2,\\
  m^2y^3+m(m^2-2m-2)y^2+\bigl((m+1)^2-2m^2(m+1)\bigr)y+m(m+1)^2 .
\end{gather*}
Since $(m^2-1)(2m+1)+(m+1)^2=(m+1)\bigl((m-1)(2m+1)+m+1\bigr)=2m^2(m+1)$, their difference is $m^2(m+1)y/p$. So
\begin{equation}\label{eq:det}
  AW-B^2=\frac{(m+1)(m-2-y)\,y}{p^3m^2}>0 .
\end{equation}
Therefore $Aa^2+2Baw+Ww^2$ is positive definite, and by \eqref{eq:squares} we have $h\ge0$, with equality only if
$a=b=w=V=0$.

\medskip
\emph{The terms with $s_i=0$.} Again we omit the index. Since $\rho\le-1/p<0$, we have $\rho=-1$ and $y=p-1=m-2$, and only
$a$, $V$ and $C$ occur. The only term with $C$ is $-2\kappa(m-2)C^2$, so we choose $C=0$. What is left is
\begin{equation}\label{eq:casetop}
  (m-2)\bigl(3a^2+2\kappa aV+V^2\bigr)=(m-2)\bigl((V+\kappa a)^2+(3-\kappa^2)a^2\bigr)\ge0,
\end{equation}
because $\kappa\le4/3$ for $m\ge3$. This proves $H_k(a,b,w;V,C)\ge0$.

\medskip
\emph{Equality.} Let $V=0$, and suppose that $H_k=0$ for the $C$ that we have chosen. All terms are nonnegative, so all of
them are $0$. In the case $0<y_i<m-2$ this gives $a_i=b_i=w_i=0$, and in the case $y_i=m-2$ it gives $a_i=0$. So $a_i\ne0$ is
possible only if $y_i=0$, and hence $Ya=0$. This is (a). If $a=0$, then \eqref{eq:casezero} gives $b_i=w_i=0$ also for
$y_i=0$. So $b,w\in Z$, and \eqref{eq:Z} gives $w=mR'b=m\tau_kb$. This is (b).
\end{proof}

Thus Proposition~\ref{prop:main} is proved, and with it the bound \eqref{eq:bound}.

\section{Equality}\label{sec:equality}

\begin{proposition}\label{prop:equality}
Let $g\ne0$ be a function with mean $0$ and $\norm{A_1g}^2=(n+1)(n-2)\norm g^2$. Then $P$ is disconnected. If $n\ge3$, then
moreover $g_1\ne0$, and $g_1(x)$ depends only on the connected component of $P$ that contains the letter $x_1$.
\end{proposition}

\begin{proof}
If $n=2$, then $P$ is an antichain, because it is not a chain. So let $n\ge3$.

\medskip
\emph{The function $g_1$.} We use \eqref{eq:step} for $k=1$ and $V=0$, so that $m=n$, with the $C$ from
Lemma~\ref{lem:positive}. Since $g_{\ge1}=g$ and $w_1=A_1g$, we have $\Delta_1(g,0)=0$. All four terms on the right side of
\eqref{eq:step} are nonnegative, so all of them are $0$. This gives $H_1=0$ and $\tau_1u_i=ng_i$, that is, $u_i=n\tau_1g_i$
for $3\le i\le n-1$. Let $a=g_1$. By Lemma~\ref{lem:positive}(a) we have $Y_1a=0$.

Suppose that $a=0$. By Lemma~\ref{lem:positive}(b) the part of $w_2$ in $D_2$ is $n\tau_1g_2$. So
$w_2=n\tau_1(g_2+g_3+\dots+g_{n-1})=n\tau_1g$, and \eqref{eq:rec} gives $A_1g=w_1=g+\tau_1w_2=(n+1)g$. Then
$\norm{A_1g}^2=(n+1)^2\norm g^2>(n+1)(n-2)\norm g^2$, a contradiction. Hence $a\ne0$.

\medskip
\emph{Following $a$ through the word.} Let $a_1=a$, and let $a_{k+1}=S_ka_k\in D_{k+1}$ for $1\le k\le n-2$. We show that
\[
  Y_ka_k=0\quad(1\le k\le n-1),\qquad\beta_k(a_k)=0\quad(1\le k\le n-2).
\]
We know that $Y_1a_1=0$. Let $k\le n-2$ and $Y_ka_k=0$. Since $R_k$ and $Y_k$ commute, Lemma~\ref{lem:SYS} gives
\[
  \ip{a_{k+1}}{Y_{k+1}a_{k+1}}=-(n-k-1)\,\beta_k(a_k).
\]
The left side is nonnegative, the right side is nonpositive, and $n-k-1\ge1$. So both are $0$. Hence $\beta_k(a_k)=0$, and
$Y_{k+1}a_{k+1}=0$ because $Y_{k+1}\ge0$.

The equation $Y_ka_k=0$ means $R_ka_k=-\frac1{n-k}a_k$. So
\[
  a_{k+1}=\tau_ka_k-R_ka_k=\tau_ka_k+\frac1{n-k}a_k\qquad(1\le k\le n-2).
\]
We compare $a_k$ with the function $F_k(x)=a(x\cdot T_{k1})$, for $1\le k\le n-1$. The move $T_{k+1,1}$ first applies $\tau_k$
and then does the same as $T_{k1}$. So $F_1=a$ and $F_{k+1}=\tau_kF_k$. By induction on $k$ we see that $a_k-F_k$ depends
only on the first $k-1$ letters. For $k=1$ the difference is $0$. If the claim is true for $k$, then $\tau_k(a_k-F_k)=a_k-F_k$ by
Lemma~\ref{lem:commute}(a), and
\[
  a_{k+1}-F_{k+1}=\tau_k(a_k-F_k)+\frac1{n-k}a_k=(a_k-F_k)+\frac1{n-k}a_k
\]
depends only on the first $k$ letters.

By Lemma~\ref{lem:three}, $\beta_k(a_k)=0$ says that $a_k(x)=a_k(\tau_kx)$ for all words $x$ in which $x_k$ and $x_{k+1}$ are
incomparable and both are below $x_{k+2}$. The words $x$ and $\tau_kx$ have the same first $k-1$ letters. So we can replace
$a_k$ by $F_k$, and we get for $1\le k\le n-2$ and $x\in L$
\begin{equation}\label{eq:F}
  F_k(x)=F_k(\tau_kx)\quad\text{if $x_k$ and $x_{k+1}$ are incomparable and both are below $x_{k+2}$.}
\end{equation}

\medskip
\emph{The values of $a$.} For a minimal element $i$ of $P$ let $a(i)$ be the value of $a$ on the words with first letter
$i$. In the move $T_{k1}$ the letter at position $k$ walks to position $1$. Whenever a letter is stopped by its left neighbor,
this neighbor is smaller, and it goes on instead. So the letter that arrives at position $1$ is a minimal element $i\le x_k$, and
$F_k(x)=a(i)$.

We claim that for every $\zeta\in P$ the function $a$ has the same value on all minimal elements $i\le\zeta$. We call this
value $v(\zeta)$. The proof is by induction on the number of elements below $\zeta$. If $\zeta$ is minimal, there is nothing to
show. Otherwise every minimal element below $\zeta$ is below or equal to an element that is covered by $\zeta$, and for the
elements covered by $\zeta$ the claim is true by induction. So we have to show that $v(\xi)=v(\eta)$ for every two different
elements $\xi$ and $\eta$ that are covered by $\zeta$. These two are incomparable. Let $J$ be the set of all elements below
$\zeta$ except $\xi$ and $\eta$. If $d\in J$ and $d'<d$, then $d'$ is below $\zeta$, and it is neither $\xi$ nor $\eta$, since
$\zeta$ covers these two. Thus $J$ contains with every element all smaller elements. The same is true for $J\cup\{\xi\}$,
$J\cup\{\xi,\eta\}$ and $J\cup\{\xi,\eta,\zeta\}$. So there is a word $x\in L$ that begins with the elements of $J$ in some
order, followed by $\xi$, $\eta$ and $\zeta$. With $k=|J|+1$ we have $x_k=\xi$, $x_{k+1}=\eta$, $x_{k+2}=\zeta$, and in particular
$k\le n-2$. Since the letter at position $k$ of $\tau_kx$ is $\eta$, equation \eqref{eq:F} gives
$v(\xi)=F_k(x)=F_k(\tau_kx)=v(\eta)$. This proves the claim.

If $\zeta<\zeta'$ in $P$, then every minimal element that is below or equal to $\zeta$ is also below $\zeta'$, and so
$v(\zeta)=v(\zeta')$. Hence $v$ is constant on every connected component of $P$. The value of $a$ at a word $x$ is
$a(x_1)=v(x_1)$, so it depends only on the component that contains $x_1$. If $P$ were connected, $a$ would be constant. This is
impossible, because $a$ has mean $0$ and is not $0$. So $P$ is disconnected.
\end{proof}

\section{The eigenfunctions}\label{sec:eigenfunctions}

That $(1+1/n)(1-2/n)$ is an eigenvalue for every disconnected poset was proved in \cite[Corollary 3.6]{AST}, by a
reduction to disjoint unions of chains. Here is a direct computation, which also gives the eigenfunctions.

\begin{proposition}\label{prop:attained}
Let $P$ be disconnected, and let $c:P\to\RR$ be constant on every component of $P$ with $\sum_{q\in P}c(q)=0$. Then the
function $G_c(x)=\sum_{i=1}^ni\,c(x_i)$ has mean $0$ and satisfies $n^2MG_c=(n+1)(n-2)\,G_c$. If $c\ne0$, then $G_c\ne0$.
\end{proposition}

\begin{proof}
Let $c_i$ be the function $c_i(x)=c(x_i)$ on $L$. Then $G_c=\sum_iic_i$ and $\sum_ic_i=0$. Comparable letters lie in the same
component and have the same value of $c$. So in any case the values of $c$ along the word $\tau_kx$ are those along $x$ with
the $k$th and the $(k+1)$st value exchanged. It follows that the values along $x\cdot T_{1j}$ and along $x\cdot T_{i1}$ are
\[
  c_2,\dots,c_j,c_1,c_{j+1},\dots,c_n\qquad\text{and}\qquad c_i,c_1,\dots,c_{i-1},c_{i+1},\dots,c_n,
\]
taken at $x$. Hence
\[
  G_c(x\cdot T_{1j})=G_c+j\,c_1-\sum_{l=1}^jc_l,\qquad
  G_c(x\cdot T_{i1})=G_c-(i-1)c_i+\sum_{l=1}^{i-1}c_l,
\]
where the right sides are taken at $x$. We have $(A_1f)(x)=\sum_jf(x\cdot T_{1j})$ and $(A_1^*f)(x)=\sum_if(x\cdot T_{i1})$. Since
$\sum_lc_l=0$, summing over $j$ and over $i$ gives
\begin{align*}
  A_1G_c&=nG_c+\frac{n(n+1)}2\,c_1-\sum_{l=1}^n(n+1-l)c_l=(n+1)G_c+\frac{n(n+1)}2\,c_1,\\
  A_1^*G_c&=nG_c-\sum_{i=1}^n(i-1)c_i+\sum_{l=1}^n(n-l)c_l=(n-2)G_c .
\end{align*}
The first letter of $x\cdot T_{i1}$ has the value $c_i(x)$, so $A_1^*c_1=\sum_ic_i=0$. Together we get
$n^2MG_c=A_1^*A_1G_c=(n+1)(n-2)G_c$. As an eigenfunction for an eigenvalue different from $1$, the function $G_c$ is
orthogonal to the constants, so its mean is $0$.

Let $c\ne0$. Then $c$ takes at least two different values, because its sum is $0$. So every word $x$ has two neighboring letters
with $c(x_i)\ne c(x_{i+1})$. They lie in different components and are incomparable. Therefore $\tau_i$ exchanges them, and
$G_c(\tau_ix)-G_c(x)=c(x_i)-c(x_{i+1})\ne0$. Hence $G_c\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:factor} all eigenvalues of $M$ are nonnegative. The bound \eqref{eq:bound} is Proposition~\ref{prop:main}
for $k=1$ and $V=0$, and as we saw in Section~\ref{sec:operators} it implies \eqref{eq:conj}. By \eqref{eq:equality} equality
holds in \eqref{eq:conj} if and only if there is a function $g\ne0$ with mean $0$ and equality in \eqref{eq:bound}. If there is
one, then $P$ is disconnected by Proposition~\ref{prop:equality}. If $P$ is disconnected, then there is a $c\ne0$ as in
Proposition~\ref{prop:attained}, and $g=G_c$ is such a function.

Now let $P$ have $r\ge2$ components, and let $E$ be the eigenspace of $M$ for the eigenvalue $(1+1/n)(1-2/n)$. The functions $c$
in Proposition~\ref{prop:attained} form a space of dimension $r-1$, and $c\mapsto G_c$ is an injective linear map from this space
to $E$. So it is enough to show that $\dim E\le r-1$. All functions in $E$ have mean $0$. If $n=2$, then $r=2$ and $|L|=2$, and
the functions with mean $0$ form a space of dimension $1$. Let $n\ge3$. By \eqref{eq:equality} and
Proposition~\ref{prop:equality} the linear map $g\mapsto g_1$ is injective on $E$, and its values are functions with mean $0$
that depend only on the component of the first letter. Every component contains a minimal element of $P$, and this element
is the first letter of some word. So such a function is given by one number for each of the $r$ components, and that its
mean is $0$ is one linear condition on these numbers, with positive coefficients. Hence $\dim E\le r-1$.
\end{proof}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, and run for
less than a minute each. All tests use exact arithmetic.

The program \file{verify.py} makes a list of all posets with at most $6$ elements. For every poset with at most $5$ elements
that is not a chain, and for the $271$ posets with $6$ elements that are not a chain and have at most $60$ linear extensions, it
builds the matrix $n^2M$ from the definition \eqref{eq:M}. By elimination with whole numbers it shows that
$(n+1)(n-2)-n^2M$ has no negative eigenvalue on the functions with mean $0$, and that $0$ is an eigenvalue of multiplicity $r-1$,
where $r$ is the number of components. It also checks the eigenfunctions $G_c$, Lemmas~\ref{lem:first} and~\ref{lem:three}, and
Lemma~\ref{lem:fishburn} for all posets with at most $6$ elements. For those of the posets above that have at most $60$ linear
extensions, it checks Proposition~\ref{prop:main} for all $k$ as a statement about a form in $g$ and $V$ together.

The program \file{second\_check.py} shares no code with the first one. For all posets with at most $5$ elements it finds
the numbers of eigenvalues above the bound and equal to the bound from the characteristic polynomial of $n^2M$, and it
checks Lemma~\ref{lem:factor}. It tests Lemma~\ref{lem:SYS} and the identity \eqref{eq:step} with random functions on
$686$ naturally labeled posets with $3$ to $6$ elements, which are $235$ different posets up to isomorphism, and the
formulas of Section~\ref{sec:positive} at many rational points. For all posets with at most $6$ elements it checks the
last step of Section~\ref{sec:equality}, which leads from \eqref{eq:F} to the connected components.

No computation is used in the proofs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}